\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[margin=1.06in]{geometry}

\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Thermal settings that identify a hidden kinetic network from one reporter},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{e_0}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}

\title{Thermal settings that identify\\a hidden kinetic network from one reporter}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
A reporter that detects only one state of a continuous-time Markov chain need not distinguish different kinetic networks at a single temperature. We ask how many inverse-temperature settings suffice if the experiment can switch between them while preserving the hidden state. For a generic complete network on $n\geq3$ states with $K$ Arrhenius pathways per directed edge, $2K$ equally spaced settings leave a continuous ambiguity, whereas $2K+1$ leave only a finite list among models of the same size with at most $K$ pathways per edge. One further randomly chosen setting distinguishes that list almost surely. For an even directed cycle of length at least four whose barriers alternate between two values, three equally spaced settings determine every rate law and the graph, even among same-size alternatives with arbitrary nonnegative activation measures. Two settings do not suffice uniformly. For the cycle, positivity of thermal moments is used to turn a signed realization equivalence into a permutation of physical states. The results concern exact switching records, not three scalar readings or a finite-noise recovery guarantee.
\end{abstract}

\section{What the temperature switch measures}
Imagine preparing a molecule in one fluorescent configuration, changing the temperature while the molecule moves among hidden configurations, and asking only whether it has returned to the fluorescent state. At a fixed temperature there can be many Markov generators with the same return curve. Switching ties their possible coordinate changes together. It does not, by itself, force the common coordinates to label physical configurations. An arbitrary real change of coordinates in a neighborhood of the identity may preserve all measured signals and all positive rates at the sampled settings.

We study the additional constraint that rates at different temperatures arise from positive Arrhenius pathways. The number of thermal settings, rather than the number of possible switching protocols, is our resource. There are two distinct answers. With a bounded number of channels per edge, one additional moment beyond ordinary exponential interpolation suffices for a \emph{finite} generic list. For a sparse family with two extensively shared barriers we obtain a different conclusion: three settings force a unique physical graph without any channel cap on a competing realization. The claim is not that three settings identify a generic one-channel network of every size.

\paragraph{Data and conventions.}
A column-conservative generator $Q(t)$ on $\{0,\ldots,n-1\}$ has $q_{ij}\ge0$ for $i\ne j$, the rate from $j$ to $i$, and $\one^T Q=0$. The dimension $n$ is fixed throughout each comparison. Both the preparation and the reporter select state $0$. Normalize inverse temperature by $t=(\beta-\beta_0)/\Delta$, $\Delta>0$. A single channel with prefactor $\nu$ and positive barrier $a$ contributes $wr^t$, where $w=\nu e^{-\beta_0a}$ and $r=e^{-\Delta a}\in(0,1)$. Under the broader comparison class the off-diagonal rates at setting $\ell$ may instead be moments $\int_{[0,1]} z^\ell\,d\mu_{ij}(z)$ of any finite nonnegative measure; $z^0=1$, including at zero. Here a single measure on each edge must represent all its sampled rates; when comparing full laws its transform defines that same edge off the grid. Separate measures fitted at individual settings are not permitted. The zero measure denotes an absent edge; ``positive measure'' below means nonnegative, including zero. Under a change of temperature, the coordinate state persists. For an allowed set of settings $\mathcal L$ we observe the exact scalars
\begin{equation}\label{eq:data}
 \ee^T e^{u_hQ(\ell_h)}\cdots e^{u_1Q(\ell_1)}\ee,\qquad
 h\ge0,\quad \ell_j\in\mathcal L,\quad u_j\ge0 .
\end{equation}
No preparation or measurement of other states is presumed. The control choices are unrestricted within $\mathcal L$; a hold of arbitrary nonnegative duration is allowed.

\paragraph{Results in brief.}
Section~\ref{sec:finite} gives the generic finite-list transition at $2K+1$ and almost-sure separation by a further setting. Section~\ref{sec:private} uses incoming and outgoing reporter signatures to identify the state basis without an alternative channel bound, and obtains a sharp global bound for three states. Section~\ref{sec:cycle} treats the opposite situation, where most states do not touch the reporter and individual signatures fail. The cycle theorem is global for \emph{every} choice of positive edge weights in its family. Section~\ref{sec:sharp} supplies a counterexample and a small dense perturbation that destroys even continuum identifiability. Finally we compare with detailed balance, a different restriction that can identify the basis at two controls.

\paragraph{Relation to previous work.}
Kienker~\cite{kienker} shows that aggregate equivalence can persist under parameter-dependent rates and discusses how a voltage step can distinguish models. Mill, Neymeyr and Sawall~\cite{mill} couple concentration trajectories at several temperatures to a common unknown spectroscopic factor. Their data are not our switched scalar returns; we do not assert priority over their full results. Realization from scalar words and equivalence of minimal switched systems are standard~\cite{pet}. Prony reconstruction and confluent Vandermonde determinants concern directly available exponential sequences~\cite{prony,batenkov}. Here the edge sequences themselves are unknown up to a \emph{common signed similarity}. Our generic threshold is obtained by testing the transversality of that similarity orbit to the edge moment constraints. Our sparse threshold uses squared interpolation polynomials (compare Lemma~2.5 of \cite{curto}) on entire mode generators, followed by a state-space argument related to positive realization and stochastic machines~\cite{benvenuti,paz}. Identifiability results for fixed directed compartment graphs~\cite{ahmed,bortner} concern a different comparison class: our alternative need not share the cycle topology.

\section{What is determined before imposing rate laws}
Write $Q_w=Q_{\ell_h}\cdots Q_{\ell_1}$ for a word $w$, including $Q_\emptyset=I$. Differentiation in all holds in \eqref{eq:data} recovers $\ee^T Q_w\ee$. Conversely equality of all words implies equality of the analytic series for all protocols. The system is \emph{minimal} if the columns $Q_w\ee$ span $\R^n$ and the rows $\ee^T Q_w$ span its dual.

\begin{lemma}\label{lem:real}
If a minimal $n$-state tuple and an $n$-state alternative have equal records, the alternative is minimal and a unique invertible $S$ satisfies
\[
  Q'_\ell=S Q_\ell S^{-1},\qquad S\ee=\ee,\quad \ee^TS=\ee^T,\quad
  \one^TS=\one^T .
\]
Thus $S=\diag(1,H)$ with $\one^TH=\one^T$ on hidden states. There is no presumption that either matrix is entrywise positive.
\end{lemma}
\begin{proof}
Pick bases of reachable columns and observable rows. Their matrix of pairings is an invertible word Hankel minor and has the same entries for the alternative, so both sets span there as well. Map $Q_w\ee$ to $Q'_w\ee$. Every relation among the first columns also holds among the second, by testing against the spanning observable rows and using word equality. Hence the map is well defined, invertible and unique. Prepending a letter proves the intertwining identity and the empty word fixes the preparation. Applying the common observations gives the row identity. For a nonempty word both $\one^T Q_w\ee$ and $\one^T Q'_w\ee$ vanish, while the empty word has mass one. This proves conservation on a basis.
\end{proof}

Bases may be selected from words of length at most $n-1$: the span of all words of length at most $k$ either grows or becomes invariant under all generators. With the selected columns $R$ and rows $O$, both $OR$ and $OQ_\ell R$ come from words of length at most $2n-1$. Thus $(OR)^{-1}(OQ_\ell R)=R^{-1}Q_\ell R$ recovers a common abstract representation. The reporter-preserving conservative group in Lemma~\ref{lem:real} has dimension $d=(n-1)(n-2)$ and acts freely on minimal anchored tuples, since a commuting transformation fixing $\ee$ fixes all reachable columns. These facts locate the physical ambiguity to be tested against the thermal law.

\section{A sharp transition to a finite list}\label{sec:finite}
For this section a complete directed graph has exactly $K\ge1$ distinct nodes on each directed edge:
\begin{equation}
 y_\ell=q_{ij}(\ell)=\sum_{c=1}^K w_c r_c^\ell,\qquad w_c>0,\quad 0<r_c<1 .
\end{equation}
Edges have independent parameters here. Comparison models have at most $K$ positive distinct terms per directed edge, including zero edges. Ordering of channels and permutation of hidden states do not count as differences. Generic means outside a proper algebraic exceptional set of the parameters, intersected with this open positive domain.

\begin{theorem}\label{th:finite}
Let $n\ge3$. Take the first anchor as $t=0$ and its spacing as one, absorbing the physical offset into the weights and spacing into the nodes. At $2K$ consecutive equally spaced inverse-temperature settings, a generic true model belongs locally to a $d$-dimensional family of indistinguishable positive models. At $2K+1$ such settings it is locally identifiable and its entire same-size comparison list is finite. One further setting drawn with a density on any interval of positive length in the permitted range of $t$ (physically, $\beta_0+\Delta t>0$) identifies the complete collection of rate laws almost surely. The exceptional last settings may depend on the network. No necessity for the $2K+2$ total is asserted.
\end{theorem}

\paragraph{Edge geometry.}
The first $2K$ scalar moments of an edge provide local coordinates. The Jacobian columns in $(w_c,r_c)$ are $(r_c^\ell)_\ell$ and $(w_c\ell r_c^{\ell-1})_\ell$. The confluent Vandermonde determinant is, up to sign,
$\prod_c w_c\prod_{b<c}(r_c-r_b)^4$. This also follows by colliding pairs of ordinary Vandermonde nodes after replacing one column by its difference quotient. For the additional moment let $M=(y_{a+b})_{0\le a,b\le K}$ and $p(z)=\prod_c(z-r_c)$. The moment matrix is a Vandermonde Gram matrix of rank $K$, and its kernel is the span of the coefficient vector of $p$. Since $p$ is monic, the adjugate of $M$ is $\kappa pp^T$ in coefficient-vector notation, where $\kappa$ is the strictly positive leading $K\times K$ Hankel minor. Consequently
\begin{equation}\label{eq:normal}
 D\det M[\delta y]=\kappa\sum_{\ell=0}^{2K}[z^\ell]p(z)^2\,\delta y_\ell .
\end{equation}
This normal vanishes on every edge-parameter tangent, since both $p^2$ and its derivative vanish at each true node.

\paragraph{Continuous ambiguity.}
At $2K$ settings take $S$ in the conservative reporter group close enough to $I$. Every edge of the transformed samples has a unique nearby positive $K$-term representation by the inverse function theorem. There are only finitely many edges, so the same neighborhood works for all of them. The resulting physical generators have identical records and freeness gives $d$ distinct parameters locally. Conversely all sufficiently close equivalent realizations arise in this fashion, since the invertible Hankel minor determines their similarity continuously. Minimality is verified at a positive witness below and is generic.

\paragraph{A full-rank witness.}
Put $m=n-1$. Take disjoint sets of $K$ low and $K$ high nodes and define mixtures $u_\ell=\sum_c a_c s_c^\ell$ and $v_\ell=\sum_c b_c R_c^\ell$ on them with positive weights. Set $q_{ij}(\ell)=\eta u_\ell$ for distinct hidden $i,j$ and $q_{0j}(\ell)=\alpha_j v_\ell$ for $j>0$, where the $\alpha_j>0$ are distinct and $\eta>0$ is small. Choose any positive regular $K$-term reporter departures. At $\eta=0$, one fixed setting gives a bidirectional star with distinct hidden exits. The positive star is diagonally similar to a symmetric arrowhead matrix. No eigenvector has zero reporter coordinate: such a vector would have support on at most one hidden coordinate, contradicting the reporter equation. This also excludes repeated eigenvalues and gives full row and column Krylov ranks. These open conditions persist for small positive $\eta$.

Let $X$ be the hidden block of an infinitesimal conservative similarity, with $\one^T X=0$. Write $J=\one\one^T$. The true hidden generator block is $\eta u_\ell J-\diag(\alpha_j v_\ell+m\eta u_\ell)$. Its commutator with $X$ at $i\ne j$ is therefore
\[
 \eta u_\ell(X\one)_i+(\alpha_i-\alpha_j)v_\ell X_{ij}.
\]
Apply \eqref{eq:normal} to each hidden edge, now with $p(z)=\prod_c(z-s_c)$. The $u_\ell$ term vanishes. Apart from the positive edge factor $\kappa$, the constraint becomes
\begin{equation}
  (\alpha_i-\alpha_j)\left(\sum_c b_c p(R_c)^2\right)X_{ij}=0 .
\end{equation}
Every scalar coefficient is nonzero. The hidden off-diagonal entries are all $d$ free coordinates of $X$; column conservation fixes the diagonal. Thus no nonzero similarity tangent is tangent to all edge constraints.

\paragraph{Why distant alternatives also form a finite list.}
The vector $W$ of scalar words through length $2n-1$ is polynomial in all $P=2Kn(n-1)$ parameters, since the anchor levels are integers $0,\ldots,2K$. At the witness choose $R,O$ from the powers of the cyclic single setting. If $\delta W=0$, then the derivatives of the abstract matrices $R^{-1}Q_\ell R$, their readout $\ee^TR$, and their conserved row $\one^TR=(1,0,\ldots,0)$ vanish. Differentiating gives $\delta Q_\ell=[\delta R R^{-1},Q_\ell]$, and $\delta R R^{-1}$ has zero reporter row and column and zero column sums. By the witness it vanishes; by the edge Jacobian every parameter tangent vanishes. Thus $DW$ has full column rank.

On the irreducible complex affine parameter space the image closure has dimension $P$. The generic fiber has dimension zero; after restricting to a nonempty open in the image, every fiber there is zero-dimensional and finite (Lemma~29.52.1 of \cite{stacks}, applied to the affine map onto its image closure). Taking its inverse image is what controls alternatives far from the chosen point, unlike an inverse-function argument alone. A law with fewer than $K$ distinct terms pads to $K$ slots with a zero weight. Its unused node can vary freely without changing $W$, so such a law cannot occur over the finite-fiber open set. The full-rank condition and minimality persist upon taking the appropriate open intersections. Nonempty algebraic opens intersect the open positive parameter set densely.

\paragraph{Separation of the list.}
Impose in addition that all reporter-return nodes across all hidden states are distinct. For each candidate the anchor similarity is unique. If its hidden inverse $H^{-1}$ is not monomial, some column has at least two nonzero entries. The corresponding reporter-return rate in $Q(t)S^{-1}$ contains at least $2K$ distinct real exponential terms with nonzero coefficients, since the incoming supports are disjoint. Its difference from the candidate's at-most-$K$ rate cannot vanish identically. A real sum of $h$ distinct exponentials that does not vanish identically has at most $h-1$ distinct real zeros: combine equal exponents first, divide by one exponential and induct using Rolle's theorem on the derivative. Consequently only finitely many new settings can extend this similarity. Any extending similarity must already agree with the one on the anchor tuple. If $H^{-1}$ is monomial then $S$ is a permutation by conservation. In this basis any difference of two edge laws has at most $2K$ nodes and vanishes at the first $2K$ settings, hence its Vandermonde coefficient system is zero. A finite union of exceptional finite sets has probability zero. This completes the proof of Theorem~\ref{th:finite}.

A full switching record at the extra setting is not necessary once the finite anchor list is known. Choose a separator $t_*$ outside the finite exceptional set. In the true basis let $D=Q(t_*)-S^{-1}Q'(t_*)S$ for a false candidate. The return-row calculation gives $\ee^TD\ne0$. On the same generic set $Q_0$ is cyclic from $\ee$ by the star witness. Thus $\ee^T D e^{vQ_0}\ee$ cannot vanish for all $v>0$: its derivatives at zero test a basis. This is the derivative at $u=0$ of the difference between the true and candidate returns for an anchor hold $v$ followed by a hold $u$ at $t_*$. The difference is a nonzero real-analytic function of the two hold times. Its zero set has area zero, and a finite union of such sets still has area zero. One such scalar return therefore validates the list almost surely for a pair of hold times drawn with a joint density. This is an exact validation \emph{after} the anchor experiments, not identification from one scalar alone; compare the analytic experiment-separation principle of Sontag~\cite{sontag}.

In particular one channel per edge needs three settings for a finite generic list and at most four for generic global identification. This does not resolve whether a fourth is ever necessary for generic complete networks of size $n\ge4$.

\section{Reporter signatures without a channel cap}\label{sec:private}
Suppose each true reporter-return measure $\mu_j$ for $j\to0$ and reporter-departure measure $\nu_j$ for $0\to j$ has finite support. Call a node \emph{private} to $j$ if no other hidden state has it in that same direction. Assume each of $\mu_j,\nu_j$ has a private node. Define
\[
 D=\max_j \max\!\left(
 \left|\bigcup_{k\ne j}\supp\mu_k\right|,
 \left|\bigcup_{k\ne j}\supp\nu_k\right|\right).
\]
\begin{proposition}\label{pr:private}
At the $2D+1$ settings $0,\ldots,2D$, every same-size alternative admitting positive reporter-adjacent activation measures and matching the record is a hidden permutation of the sampled generators. Neither a channel bound nor an interpolation law on hidden-to-hidden edges is needed. For those edges the conclusion is only about the sampled generators.
\end{proposition}
\begin{proof}
For incoming state $j$ let $p_j$ be the monic polynomial vanishing exactly on the union of the other incoming supports. Testing against $p_j^2$, which has degree at most $2D$, kills all other incoming measures and gives $c_j>0$ on $\mu_j$. The moment columns of the incoming states therefore have full rank; the outgoing analog has full rank as well. Together with $\ee$, the vectors $Q_\ell\ee$ span, and the corresponding rows span the dual. This gives minimality. In the alternative, reporter-return moment sequences transform on the right by $H^{-1}$. Testing its $a$th sequence gives $0\le c_j(H^{-1})_{ja}$. Applying the outgoing test to the departure sequences gives $H_{aj}\ge0$. An invertible nonnegative matrix with a nonnegative inverse is monomial: in an off-diagonal entry of their product every summand vanishes. If a row of the first matrix had two positive entries, the corresponding two rows of the inverse could be supported in only the same one column, contradicting invertibility. The column sums force the remaining entries to be one.
\end{proof}
Figure~\ref{fig:private} illustrates the sign test when all three return measures share a node; a private node in the reverse direction supplies the complementary test.
\begin{figure}[htbp]
\centering\includegraphics[width=.93\linewidth]{figures/private_nodes.pdf}
\caption{Isolating a state even with a shared barrier. Each row in A is a return measure with two unit atoms: one private (dot) and one common (diamond). For state $j$, let $p_j$ be the monic polynomial with roots at all nodes seen in the other two rows. In B the entry in row $j$, column $k$ is $15625\int p_j^2\,d\mu_k$. The square gives a nonnegative test and vanishes on every competing true state. Its degree is six, so these responses can be evaluated from seven moments.}\label{fig:private}
\end{figure}

All required Hankel bases here use words of length at most one, so inserted words through length three suffice for the conclusion among $n$-state alternatives. For three states and $K$ channels per directed edge there is just one other hidden state, so $D=K$ and disjoint same-direction supports, hence privacy, are generic. In the bounded-channel comparison class, Vandermonde recovery in the known basis and Theorem~\ref{th:finite}'s lower bound give a \emph{sharp generic global} count of $2K+1$ for $n=3$. For unrestricted hidden edges, basis recovery need not give off-grid recovery. For example, at nodes $j/7$ for $1\le j\le6$ perturb six unit weights by $(-1,5,-10,10,-5,1)/20$. All weights stay positive. The first five moments are unchanged by the fifth-difference identity, but the change at degree five is $6/7^5$. This modification of an internal edge leaves every protocol at settings $0$ through $4$ unchanged.

\section{Two shared barriers on an alternating cycle}\label{sec:cycle}
What if almost no state has a private reporter signature? Consider an even directed ring with edges $j\to j+1\bmod n$, for $n=2m\ge4$. At its two types of edge the rates are
\begin{equation}\label{eq:ring}
 q_{j+1,j}(t)=
 \begin{cases} w_j r^t,&j\ {\rm even},\\ w_j s^t,&j\ {\rm odd},\end{cases}
 \qquad w_j>0,\quad r,s\in(0,1),\quad r\ne s .
\end{equation}
Weights may repeat. At $n=6$, for example, the two temperature dependencies alternate around the circuit even though only state $0$ is observed. Neither mode on its own can visit the whole cycle. One long hold in each isolated mode, taken in the right order, would move probability mass by two states. We cannot physically perform these isolated holds, but the moment constraints imply that their mathematical action must be stochastic in \emph{every} admissible representation.

\begin{theorem}\label{th:cycle}
The complete scalar switching record at the three settings $t=0,1,2$ identifies \eqref{eq:ring}, up to a hidden permutation, among all $n$-state Markov networks whose off-diagonal rates are moments of finite nonnegative activation measures on $[0,1]$. The alternative topology, supports and numbers of pathways are unknown, and continuous measures are allowed. All edge measures, not just the three sampled generators, are unique. Two settings cannot give the same uniform assertion.
\end{theorem}

\paragraph{Positive filters.}
More generally let $Q(t)=\sum_{a=1}^M r_a^t A_a$ with distinct global nodes and generator coefficients $A_a$. For $0\le\ell\le2M-2$ define $c_{a\ell}$ by
\[
 f_a(z)=\prod_{b\ne a}\frac{(z-r_b)^2}{(r_a-r_b)^2}
       =\sum_\ell c_{a\ell}z^\ell .
\]
Then $\sum_\ell c_{a\ell}Q_\ell=A_a$. In any equivalent minimal realization, $(SA_aS^{-1})_{ij}=\int f_a\,d\mu'_{ij}\ge0$ for every $i\ne j$. The column sums vanish, so every transformed mode is a generator. This uses positivity on whole positive measures, not the assertion that sampled rates are merely positive and decreasing. In the two-node case
\begin{equation}\label{eq:filter}
 A=\frac{Q_2-2sQ_1+s^2Q_0}{(r-s)^2},\qquad
 B=\frac{Q_2-2rQ_1+r^2Q_0}{(r-s)^2}
\end{equation}
recover the even and odd modes respectively.

\begin{lemma}\label{lem:simplex}
Let $\mathcal T$ be the closed semigroup of products of the exponentials $e^{u A_a}$, $u\ge0$, including $I$. Suppose the sampled tuple is minimal. If every $e_j$ can be obtained as $T_j\ee$ with $T_j\in\mathcal T$, and for each $j\ne k$ there is $O\in\mathcal T$ with $\{\ee^T O e_j,\ee^T O e_k\}=\{0,1\}$, every same-size positive-measure alternative agreeing at $0,\ldots,2M-2$ has $S$ a permutation.
\end{lemma}
\begin{proof}
Positivity of the filtered modes gives stochastic matrices $STS^{-1}$ for all $T\in\mathcal T$, including limits. Then $s_j=Se_j=(ST_jS^{-1})\ee$ is a probability vector. The row $g=\ee^T SOS^{-1}$ lies in $[0,1]^n$ and separates $s_j,s_k$ with expectation zero on one and one on the other. A probability vector with expectation zero is supported on the zero entries of $g$ and one with expectation one on its unit entries. The $n$ vectors $s_j$ have pairwise disjoint nonempty supports in $n$ coordinates, so each is a distinct pure state.
\end{proof}
Once the basis is fixed, if the true measure on an edge has $k$ distinct nodes, moments through degree $2k$ force the entire alternative measure onto that support: the square of its monic support polynomial integrates to zero. The first $k$ moments then determine the weights. For missing edges moment zero suffices. Thus $\max(2M-1,2k_{\max}+1)$ settings are sufficient under Lemma~\ref{lem:simplex}, not claimed necessary in general.

Another way to meet the lemma's hypotheses is to have filtered single-edge generators whose arcs contain a strongly connected spanning subgraph, even if other modes are shared. The long-hold map of one such arc $j\to i$ sends $e_j$ to $e_i$ and fixes the other vertices. Directed paths from the reporter reach every vertex. To check observability, fix a directed spanning tree pointing towards $0$. The reporter row after following the path from $j$ to $0$ in order is the indicator of its vertices. Subtracting the parent's path indicator gives the coordinate row $e_j^T$. The path indicators also separate any two vertices: for an ancestor and a descendant use the ancestor's path; for incomparable vertices use either path. The closed matrix algebra generated by the sampled generators contains all the filtered generators and their limiting edge maps, so these spans give linear minimality as well. The alternating cycle below has no such isolated single-edge modes.

\paragraph{The cycle meets the hypotheses.}
At $t=0$, the column $Q_0^j\ee$ for $j<n$ is supported on $0,\ldots,j$ with last entry $w_0\cdots w_{j-1}$. The column Krylov matrix is triangular and invertible. Backward traversal gives the same conclusion for row Krylov vectors in reverse cyclic order. This proves minimality independently of separation and allows all positive weights, not just generic weights.

Let $U=\lim_{u\to\infty}e^{uA}$, $V=\lim_{u\to\infty}e^{uB}$. The disjoint one-way edges make these maps deterministic: $U$ advances even states by one and fixes odd ones, while $V$ advances odd states and fixes even ones. With $C=VU$,
\[
 C^j\ee=e_{2j},\qquad UC^j\ee=e_{2j+1}.
\]
Indices are modulo $n$. For $1\le j\le m$, the row $\ee^TC^j$ indicates the pair $\{-2j,-2j+1\}$. For $0\le j<m$, the row $\ee^TC^jV$ indicates $\{-2j-1,-2j\}$. Together these are the indicators of all adjacent pairs. On a cycle of length at least four, the two pairs containing any vertex distinguish it from every other vertex. The six-state instance is shown in Figure~\ref{fig:cycle}. This establishes binary separation. The lemma gives a permutation. On a true nonzero edge the moments are $w,wx,wx^2$, with $x=r$ or $s$. They force $\int(z-x)^2\,d\mu'=0$ and thus $\mu'=w\delta_x$; zero edges remain zero. This proves the upper bound and the full-law part of Theorem~\ref{th:cycle}.

\begin{figure}[htbp]
\centering\includegraphics[width=.93\linewidth]{figures/cycle_effects.pdf}
\caption{Why one reporter separates six states. Solid arrows are even-source edges and dashed arrows are odd-source edges; node 0 is the reporter. In B each marked entry is a 1 in the row $e_0^T W$ for the indicated word $W$; unmarked entries are 0. For example, $C=VU$ sends states 4 and 5 to the reporter. No two columns have the same pattern. These words use mathematical long-hold limits of filtered modes, not laboratory controls.}\label{fig:cycle}
\end{figure}

\paragraph{An explicit reconstruction from scalar records.}
The filters used the true nodes to prove uniqueness. They need not be provided to reconstruct the cycle. Let $h_k=\ee^TQ_0^k\ee$, $H_{ab}=h_{a+b}$, $H_{\ell,ab}=\ee^TQ_0^a Q_\ell Q_0^b\ee$, $0\le a,b<n$. Compute $\widetilde Q_\ell=H^{-1}H_\ell$, with input $b=\ee$ and output $c=(h_0,\ldots,h_{n-1})$. This is the abstract representation in the basis of the $Q_0$ Krylov columns. The ratio $c\widetilde Q_1 b/(c\widetilde Q_0 b)$ equals $r$ because only one edge leaves the reporter. Now $\tau_\ell=-\tr\widetilde Q_\ell=a r^\ell+d s^\ell$ with $a,d>0$ the total even and odd weights. Hence
\[
 s=\frac{\tau_2-r\tau_1}{\tau_1-r\tau_0},\qquad \tau_1-r\tau_0=d(s-r)\ne0 .
\]
Compute the mode matrices from \eqref{eq:filter}. Their zero eigenvalues are semisimple because each is similar to a direct sum of one-way two-state blocks. If $N,Z$ span the right and left kernels of a mode, its long-hold projection in this basis is $N(Z^TN)^{-1}Z^T$: the range is the kernel and the nullspace is the range of the mode. Compute $\widetilde U,\widetilde V$ this way, set $\widetilde C=\widetilde V\widetilde U$, and put $\widetilde C^j b,\widetilde U\widetilde C^j b$ consecutively into the columns of $P$ for $0\le j<m$. Then $P^{-1}\widetilde Q_\ell P$ is the physical cycle generator. This procedure uses $O(n^2)$ exact scalar entries for the three settings, each a generator word of length at most $2n-1$. It is a reconstruction \emph{under} the cycle model, not a reliable algorithm for arbitrary noisy input.

\section{Sharpness and loss of identifiability under leakage}\label{sec:sharp}
With arbitrary measures, even known off-diagonal masses and means do not determine their distributions at two settings. The following stronger lower bound changes the graph itself, while using only one channel per nonzero edge in both networks. Set all even weights to $1$, all odd weights to $8$, $r=1/4$, $s=3/4$, and let $p=n-2$, $q=n-1$. Use the signed conservative similarity
\[
 S=I+z(e_q-e_p)e_q^T,\qquad z=1/10 .
\]
It fixes the reporter on both sides and is invertible. In $SQ(t)S^{-1}$ the edge $p\to q$ becomes $(1+z)c(t)$, $q\to0$ becomes $d(t)/(1+z)$, and a new reverse edge $q\to p$ has rate
\[
 y(t)=\frac{z}{1+z}\bigl(d(t)-(1+z)c(t)\bigr),\qquad
 c(t)=r^t,\quad d(t)=8s^t .
\]
These follow by applying $S$ to the $p,q$ columns and using $S^{-1}e_q=(e_q+ze_p)/(1+z)$. Other off-diagonal rates are unchanged. In particular
\[
 y(0)=69/110,\quad y(1)=229/440,\quad y(2)=709/1760 .
\]
Give the new reverse edge the physical single-channel rate $y(0)(229/276)^t$ instead, preserving both first samples. All entries then have nonnegative single-channel descriptions and the two sampled generators agree with the similarity transform. The identical two-setting records hide an extra edge. Yet $y(0)y(2)-y(1)^2=-1/55$, contradicting nonnegative variance for a representing measure through the third setting. No other similarity can extend the same alternative, by minimality of $Q_0$. Strict inequalities $y(0)>y(1)>0$ persist under small perturbations of positive weights and nodes. Rescaling the origin and interval in inverse temperature gives a counterexample for any prescribed two distinct settings; the three-setting theorem itself is on an equally spaced triple. This completes Theorem~\ref{th:cycle}.

Figure~\ref{fig:third} shows the failed degree-two moment test (third sampled rate) quantitatively. For fixed $y_0,y_1$, a positive measure on $[0,1]$ must have $y_1^2/y_0\le y_2\le y_1$ by nonnegative variance and $z^2\le z$. Here both endpoints are attainable: put all mass at $y_1/y_0$ for the lower endpoint, or split the mass between 0 and 1 for the upper endpoint. Convex combinations fill the displayed interval.
\begin{figure}[htbp]
\centering\includegraphics[width=.93\linewidth]{figures/third_moment.pdf}
\caption{An alternative reverse edge can match the switching data at two settings, but not at all three. A shows the rate forced by the signed similarity (crosses) and the positive one-node law (circles); marks are exact samples and dotted segments only guide the eye. B fixes the first two moments at $69/110$ and $229/440$. The required third rate $709/1760$ lies exactly $2/69$ below the lowest admissible second moment $y_2$.}\label{fig:third}
\end{figure}

The exact zeros in the separated modes are essential. With $G=\one\one^T-nI$, replace $A,B$ by $A+\epsilon G,B+\epsilon G$. This adds weak transitions between existing states; no probability is lost from the system. Both modes have strictly positive off-diagonal entries for every $\epsilon>0$. All sufficiently small reporter-preserving conservative similarities retain strictly positive off-diagonal entries in both modes. Their transformed pairs therefore give whole two-node positive-mixture families with identical records for every $t\ge0$. For each fixed sufficiently small positive $\epsilon$, the single-setting Krylov minor stays nonzero. Freeness and $d>0$ give alternatives not related by permutation. Nevertheless the perturbed families tend uniformly to \eqref{eq:ring} on $[0,\infty)$ since $0<r,s<1$. Identifiability on the cycle is not open in the larger model class; this counterexample concerns adding internal rates rather than exit from the observed system.

\section{When detailed balance supplies the state labels}\label{sec:balance}
Reversibility changes the comparison class and can lower the number of settings without contradicting the first theorem. Let $Q_0,Q_1$ be irreducible generators separately reversible with stationary laws $\pi^{(0)},\pi^{(1)}$. Suppose each single-setting realization is minimal. Define $D_\ell=\pi_0^{(\ell)}\diag(1/\pi_i^{(\ell)})$. It is positive diagonal, satisfies $Q_\ell^TD_\ell=D_\ell Q_\ell$, and $D_\ell\ee=\ee$.
\begin{proposition}
If the entries of $D_0^{-1}D_1$ are distinct, two settings determine both generators up to hidden permutation among same-size alternatives admitting an irreducible reversible generator at each setting in a common physical basis. The two settings need not have the same stationary law.
\end{proposition}
\begin{proof}
In any common realization $(A_\ell,b,c)$, at most one matrix $G_\ell$ satisfies $A_\ell^TG_\ell=G_\ell A_\ell$, $G_\ell b=c^T$, since its action on $A_\ell^j b$ must be $(A_\ell^T)^jc^T$. If $A_\ell=T^{-1}Q_\ell T$ this matrix exists and equals $T^TD_\ell T$. For equivalent physical realizations, uniqueness gives $S^TD'_\ell S=D_\ell$ for each $\ell$. Thus $S$ intertwines $D_0^{-1}D_1$ and $(D'_0)^{-1}D'_1$. Their simple diagonal spectra force $S$ to map coordinate axes to coordinate axes. Column conservation normalizes it to a permutation.
\end{proof}
For $\pi_i(\beta)\propto g_i e^{-\beta E_i}$ the axis labels are $e^{(\beta_1-\beta_0)(E_i-E_0)}$, giving relative energies under that model. The calculation does not verify a Gibbs law at unsampled temperatures.

There is also a finite positive-time version. Fix $\tau>0$, write $P_\ell=e^{\tau Q_\ell}$ and measure $f(i,j)=\ee^TP_1^iP_0^j\ee$. Reversibility and separate minimality imply simple real spectra with nonzero reporter components, so the injective real exponential preserves cyclicity. For $0\le i,j<n$, take $H_{00}(i,j)=f(0,i+j)$ and $H_{10}(i,j)=f(i,j)$. Form $H_{00}^+$ by shifting $j$ up one, and $H_{10}^+$ by shifting $i$ up one. The abstract matrices in the common $P_0$ Krylov basis are $H_{00}^{-1}H_{00}^+$ and $H_{10}^{-1}H_{10}^+$ by factorization into row and column bases. The columns and rows for each individual setting are bases, so the mixed product $H_{10}$ is invertible as well. The same metric proof recovers their axes: in the common Krylov basis the conserved row is $(1,\ldots,1)$ since every column is a probability vector. Within reversible generators the principal logarithm divided by $\tau$ recovers $Q_\ell$ because its spectrum is real. This design uses at most one switch in any record. Equal stationary laws need not work: in dimension at least four rotate hidden coordinates by a small nonpermutation orthogonal matrix fixing their all-ones vector. Conjugating two symmetric complete generators by this transformation preserves symmetry, strict positivity off diagonal, conservation and the reporter. For a generic pair such rotations change the generators.

With three individually cyclic controls one can test a necessary condition for a joint reversible model. In one common realization $(A_\ell,b,c)$ of the switched record, form the column Krylov matrix $K_\ell$ from $b$ and the row Krylov matrix $O_\ell$ from $c$ for each setting. Then $G_\ell=O_\ell^T K_\ell^{-1}$. Matrices computed in unrelated setting-specific bases cannot be compared directly. If any is not positive definite a common reversible physical realization is impossible. Otherwise set $R_i=G_0^{-1}G_i$ and $C=[R_1,R_2]$. Common diagonal physical metrics require commuting $R_i$, so $-\tr(C^2)>0$ rules out a jointly reversible description of this size. This quantity is nonnegative: after conjugation by $G_0^{1/2}$ the two ratios are symmetric and the commutator is skew-symmetric. For example, choose three states with true matrices $q_{ij}(\ell)=w_{ij}r_{ij}^\ell$ off diagonal, where
\[
 (w_{ij})=\begin{pmatrix}0&2&3\\2&0&5\\3&5&0\end{pmatrix},\qquad
 (r_{ij})=\begin{pmatrix}0&51/100&2/3\\1/2&0&3/4\\2/3&3/4&0\end{pmatrix}.
\]
For $\ell=0,1,2$ the three reachability determinants are $-31,-1321/100,-1742027/360000$. If $K_\ell=[\ee,Q_\ell\ee,Q_\ell^2\ee]$, $O_\ell$ has rows $\ee^TQ_\ell^j$, $0\le j\le2$, direct rational multiplication gives $G_\ell=O_\ell^TK_\ell^{-1}$, with all three positive definite. Here $G_0=I$, so $C=[G_1,G_2]$ and $C_{12}=-1420464/287652208375$. Thus positivity at each fixed setting does not eliminate a joint obstruction. Commutation by itself does not establish positivity of every physical rate or the existence of a Markov realization. Here indices $1,2$ denote the hidden coordinates. For this example the distinction can be made physical: each of its three single-setting records separately has a reversible birth--death realization. To see this without fitting a model, orthogonalize $e_0,Qe_0,Q^2e_0$ in the $G$ inner product, retaining leading coefficient one in each Krylov vector. With the resulting basis $V$, $J=V^{-1}QV$ is tridiagonal by self-adjointness, its subdiagonal is one and the superdiagonal entries are ratios of positive squared norms. Its spectral bound is zero, since $J$ is similar to an irreducible conservative generator. The row $h=\one^TV$ is a left zero eigenvector; irreducibility and $h_0=1$ imply $h>0$ by Perron--Frobenius applied to a nonnegative shift of $J$. Then $\diag(h)J\diag(h)^{-1}$ is a conservative birth--death generator with positive neighboring rates, hence reversible. The change of coordinates preserves the reporter on both sides because $G e_0=e_0$, $V$ starts with $e_0$, and all other columns are $G$-orthogonal to it. These bases depend on the setting; the nonzero commutator rules out a single such reversible representation for the entire switched record. Neither the witness nor its size measures entropy production.

\section{Limits of the inference}
The two mechanisms use different prior information. Bound the number of pathways on each unknown edge, and determinant constraints can remove continuous basis ambiguity generically. Instead separate true sparse modes by positive thermal filters, and a state-separating stochastic semigroup can rule out all alternative positive mixtures of the same dimension. The alternating cycle shows that even extensive barrier sharing is compatible with the second mechanism. It also shows how little this implies for a network with undetected positive leakage.

All conclusions are structural. A larger nonminimal mechanism can implement the same observed record. No finite-noise estimator, microscopic reversibility, association of forward and reverse channels, or quantification of dissipation follows. Finite exact algebraic controls can check the stated identities, but they do not certify inversion from estimated high-order return derivatives; such tables may be ill-conditioned near coinciding nodes or hidden symmetries.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\enlargethispage{9pt}
\end{document}